\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=438pt,height=686pt,headheight=13pt,headsep=15pt,footskip=28pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}

\definecolor{ink}{RGB}{21,51,75}
\definecolor{chord}{RGB}{0,101,112}
\definecolor{light}{RGB}{183,194,201}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=chord,urlcolor=chord,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={The real two-column GTZ problem with equal row norms},
  pdfauthor={Zhihan Wang},pdfsubject={Sharp submatrix selection and balanced points on the circle},
  pdfkeywords={GTZ conjecture, submatrix selection, Parseval frame, minimum diameter, Lean 4}}
\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\@oddhead{\small\color{ink}\textsc{Zhihan Wang}\hfil
 \textit{The two-column GTZ problem with equal row norms}\hfil\thepage}%
 \let\@evenhead\@oddhead}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\trans}{\mathsf T}
\newcommand{\F}{\mathcal F}
\newcommand{\Z}{\mathcal Z}
\newcommand{\D}{\mathcal D}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\id}[1]{\texttt{\small #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink}The real two-column GTZ problem\\[3pt]with equal row norms\par}
  \vspace{11pt}
  {\large Zhihan Wang\par}
  \vspace{3pt}
  {\small\href{https://orcid.org/0009-0007-5816-8489}{ORCID 0009-0007-5816-8489}\par}
\end{center}
\begin{abstract}
\noindent Let $U$ be a real $n\times 2$ matrix with orthonormal columns and equal row norms, where $n\ge 3$. We determine the sharp bound $C_n$ on the least spectral norm of the inverse of a nonsingular two-row submatrix. Write $C_n^2=n/(2-S_n)$. We prove that $S_{3k}=1$, $S_{3k+1}=\sqrt{1-1/k}$ and $S_{3k+2}=k/(k+1)$ for $k\ge 2$, with $S_3=1$, $S_4=0$ and $S_5=(\sqrt{5}-1)/2$. Equivalently, $S_n$ is the largest possible length of the shortest two-term sum of $n$ unit vectors in the plane with sum zero. We classify all extremizers. For $n\ge 6$ every extremal matrix has exactly three row directions up to sign, with multiplicities differing by at most one. The proof uses signs of triple products and two sharp projection inequalities. The main results are formalized in Lean 4.
\end{abstract}

\section{Introduction and results}\label{sec:intro}
Suppose that the measurements $Ux$ determine a vector $x\in\R^2$, but only
two measurements can be retained. If their rows form the matrix $B$, then
an error $\eta$ in the retained data changes the recovered vector by $B^{-1}\eta$.
To minimize the maximum error for $\norm{\eta}\le1$, we therefore
choose a nonsingular row pair minimizing $\norm{B^{-1}}_2$. We seek the
worst value of this minimum when the columns of $U$ are orthonormal and
all rows have equal length.

For $n\ge 3$ let $\F_n$ consist of the real $n\times 2$ matrices $U$ with
$U^{\trans}U=I_2$ and $\norm{u_i}^2=2/n$ for every row $u_i$. These rows
form an equal-norm Parseval frame. Write $U_{ij}$ for the matrix with rows
$u_i,u_j$, in that order, and put
\begin{equation}\label{eq:constant}
 b(U)=\min_{\substack{i<j\\\det U_{ij}\ne 0}}\norm{U_{ij}^{-1}}_2,
 \qquad C_n=\sup_{U\in\F_n} b(U).
\end{equation}
Here $\norm{\cdot}_2$ denotes the Euclidean operator norm. Since $U$ has
rank two, at least one admissible pair exists. Repeated rows are allowed.

To state the geometric problem, let $\Z_n$ be the set of \emph{balanced}
lists of $n$ unit vectors in $\R^2$, meaning $\sum_i z_i=0$.
We count coincident points separately and define
\begin{equation}\label{eq:circle}
 S_n=\max_{z\in\Z_n}\min_{i<j}\norm{z_i+z_j},
 \qquad d_n=\min_{z\in\Z_n}\max_{i<j}\norm{z_i-z_j}.
\end{equation}
For any two unit vectors,
\[
   \norm{z_i-z_j}^2+\norm{z_i+z_j}^2=4.
\]
Thus the longest chord identifies the two indices with the shortest sum.
We will see that the same two indices solve the row selection problem
when $z_i$ is the complex square of the normalized row $u_i/\norm{u_i}$.

The Goreinov--Tyrtyshnikov--Zamarashkin (GTZ) bound $b(U)\le\sqrt n$
holds even for unequal row norms~\cite[\S 2]{SP}. For equal row norms,
equality requires three equally frequent row directions up to
sign~\cite[Proposition 1]{Nest}. What replaces $\sqrt n$ when
$n$ is not a multiple of three? The answer depends on which of the two
nonzero residues occurs, with a further exception at $n=5$.
\newpage

\begin{theorem}[Sharp constants]\label{thm:main}
All extrema in \eqref{eq:constant} and \eqref{eq:circle} are attained. For every
$n\ge3$,
\begin{equation}\label{eq:conversion}
 C_n^2=\frac{n}{2-S_n}=\frac{n}{2-\sqrt{4-d_n^2}},
 \qquad d_n^2=4-S_n^2.
\end{equation}
Their values are given by the following table.
\begin{center}
\renewcommand{\arraystretch}{1.43}
\setlength{\tabcolsep}{11pt}
\begin{tabular}{@{}lccc@{}}
\toprule
$n$ & $S_n$ & $C_n^2$ & $d_n^2$\\
\midrule
$3k,\ k\ge 1$   & $1$ & $3k$ & $3$\\[2pt]
$3k+1,\ k\ge 2$ & $\sqrt{1-1/k}$ &
 $\dfrac{3k+1}{2-\sqrt{1-1/k}}$ & $3+1/k$\\
\addlinespace[7pt]
$3k+2,\ k\ge 2$ & $\dfrac{k}{k+1}$ &
 $\dfrac{(3k+2)(k+1)}{k+2}$ & $4-\left(\dfrac{k}{k+1}\right)^2$\\
\addlinespace[3pt]
$4$ & $0$ & $2$ & $4$\\[1pt]
$5$ & $(\sqrt5-1)/2$ & $(5+\sqrt5)/2$ & $(5+\sqrt5)/2$\\
\bottomrule
\end{tabular}
\end{center}
In particular, $C_n=\sqrt n$ precisely when $3$ divides $n$.
\end{theorem}

For the equality cases we list the normalized rows $v_i=\sqrt{n/2}\,u_i$.
We identify lists that differ by a permutation, independent sign changes
and a common orthogonal transformation. On the circle we allow permutations
and a common orthogonal transformation only. Write $e_1=(1,0)$,
$J(x,y)=(-y,x)$ and $w_\pm(t)=(t,\pm\sqrt{1-t^2})$. Define
\begin{equation}\label{eq:model}
 F(a,b;r)=
 \big(\underbrace{e_1,\ldots,e_1}_{a},\
      \underbrace{w_+(r),\ldots,w_+(r)}_{b},\
      \underbrace{w_-(r),\ldots,w_-(r)}_{b}\big).
\end{equation}

\begin{theorem}[All equality cases]\label{thm:models}
For $n=3$ or $n\ge6$, the extremal normalized rows are exactly
$F(a,b;r)$ up to the stated equivalence, where
\[
\begin{array}{c|ccc}
 n&3k&3k+1&3k+2\\ \hline
 (a,b)&(k,k)&(k+1,k)&(k,k+1)
\end{array}
\qquad r=\sqrt{\frac{2b-a}{4b}}.
\]
The extremizers for both circle problems are $F(a,b;-a/(2b))$.

For $n=4$, every admissible matrix is extremal. The normalized rows are
\[
  e_1,\ Je_1,\ w_+(t),\ Jw_+(t), \qquad 1/\sqrt2\le t\le 1,
\]
with a unique parameter $t$. The circle lists consist of two antipodal
pairs, possibly coincident.

For $n=5$, put $p=(\sqrt5-1)/4$ and $c=(\sqrt5+1)/4$. The normalized
rows are $e_1,w_\pm(c),w_\pm(p)$, and the circle list is the regular
pentagon $e_1,w_\pm(p),w_\pm(-c)$. Thus each $n\ne4$ has a single
extremal class.
\end{theorem}

\begin{corollary}\label{cor:limits}
Let $\delta_n=1-C_n/\sqrt n$. Then
\[
 \lim_{k\to\infty}(3k+1)\delta_{3k+1}=\frac34,\qquad
 \lim_{k\to\infty}(3k+2)\delta_{3k+2}=\frac32.
\]
\end{corollary}

\newpage
\begin{figure}[t]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(139,137)(-69,-75)
\put(0,0){\color{light}\scalebox{2.05}{\circle{40}}}
\put(-20.500,-35.507){\rotatebox{90.000}{\color{chord}\rule[-.85pt]{71.014pt}{1.7pt}}}
\put(-20.500,35.507){\rotatebox{-30.000}{\color{chord}\rule[-.85pt]{71.014pt}{1.7pt}}}
\put(-20.500,-35.507){\rotatebox{30.000}{\color{chord}\rule[-.85pt]{71.014pt}{1.7pt}}}
\put(0,0){\color{ink}\circle{3}}
\put(41.000,0.000){\color{ink}\circle*{5}}
\put(52.070,0.000){\makebox(0,0){\small $2$}}
\put(-20.500,35.507){\color{ink}\circle*{5}}
\put(-26.445,45.804){\makebox(0,0){\small $2$}}
\put(-20.500,-35.507){\color{ink}\circle*{5}}
\put(-26.445,-45.804){\makebox(0,0){\small $2$}}
\put(0,-65){\makebox(0,0){\small $n=6\qquad d_{6}^2=3$}}
\end{picture}%
\begin{picture}(139,137)(-69,-75)
\put(0,0){\color{light}\scalebox{2.05}{\circle{40}}}
\put(-30.750,-27.119){\rotatebox{90.000}{\color{light}\rule[-.45pt]{54.238pt}{0.9pt}}}
\put(-30.750,27.119){\rotatebox{-20.705}{\color{chord}\rule[-.85pt]{76.704pt}{1.7pt}}}
\put(-30.750,-27.119){\rotatebox{20.705}{\color{chord}\rule[-.85pt]{76.704pt}{1.7pt}}}
\put(0,0){\color{ink}\circle{3}}
\put(41.000,0.000){\color{ink}\circle*{5}}
\put(52.070,0.000){\makebox(0,0){\small $3$}}
\put(-30.750,27.119){\color{ink}\circle*{5}}
\put(-39.668,34.983){\makebox(0,0){\small $2$}}
\put(-30.750,-27.119){\color{ink}\circle*{5}}
\put(-39.668,-34.983){\makebox(0,0){\small $2$}}
\put(0,-65){\makebox(0,0){\small $n=7\qquad d_{7}^2=7/2$}}
\end{picture}%
\begin{picture}(139,137)(-69,-75)
\put(0,0){\color{light}\scalebox{2.05}{\circle{40}}}
\put(-13.667,-38.655){\rotatebox{90.000}{\color{chord}\rule[-.85pt]{77.310pt}{1.7pt}}}
\put(-13.667,38.655){\rotatebox{-35.264}{\color{light}\rule[-.45pt]{66.953pt}{0.9pt}}}
\put(-13.667,-38.655){\rotatebox{35.264}{\color{light}\rule[-.45pt]{66.953pt}{0.9pt}}}
\put(0,0){\color{ink}\circle{3}}
\put(41.000,0.000){\color{ink}\circle*{5}}
\put(52.070,0.000){\makebox(0,0){\small $2$}}
\put(-13.667,38.655){\color{ink}\circle*{5}}
\put(-17.630,49.865){\makebox(0,0){\small $3$}}
\put(-13.667,-38.655){\color{ink}\circle*{5}}
\put(-17.630,-49.865){\makebox(0,0){\small $3$}}
\put(0,-65){\makebox(0,0){\small $n=8\qquad d_{8}^2=32/9$}}
\end{picture}
\caption{Balanced lists of minimum diameter. Labels give multiplicities.
The heavy chords attain the diameter. The open circle marks the origin.}
\label{fig:triangles}
\end{figure}

\subsection*{Why the two residues differ}
Figure~\ref{fig:triangles} illustrates the change from six to eight points.
At seven points the multiplicities are $(3,2,2)$.
Balance moves the two lighter vertices towards each other, and the longest
chords meet at the heavier vertex. With eight points the multiplicities
are $(2,3,3)$. Now the unique longest chord joins the two heavier vertices.
The optimal amplification factors satisfy
$C_7^2=4+\sqrt2$ and $C_8^2=6$.

The proof starts without assuming that the points occupy just three
positions. The signs of products of three inner products partition the
rows into at most three classes above a threshold determined by the
pentagon. For $3k+1$ we project using the largest class, which contains at
least $k+1$ rows. For $3k+2$ we use the largest two classes together, which
contain at least $2k+2$ rows. The equality conditions force the classes to
collapse to individual lines.

\subsection*{Prior work}
In their work on pseudoskeleton approximations, Goreinov,
Tyrtyshnikov and Zamarashkin~\cite{GTZ} proposed the bound $\sqrt n$
on the inverse norm for an optimally chosen square row submatrix
of an $n$-row matrix with orthonormal columns. Sengupta and Pautov~\cite[\S 2]{SP} proved the
real two-column case without a restriction on the row lengths.
Nesterenko~\cite[Proposition 1]{Nest} characterized equality, and
Sun~\cite[Theorem 4.1]{Sun} gave a three-block matrix description.
In Nesterenko's criterion, a block of size $a$ has squared row length
$1/(2n)+1/(2a)$. Setting this equal to $2/n$ forces $3a=n$ for each
of the three blocks. This accounts for the divisible case and, by
compactness, strict improvement in the other cases. Theorems~\ref{thm:main} and~\ref{thm:models} quantify that
improvement and classify the matrices that attain the smaller bounds.

The geometric formulation belongs to the theory of small subset sums.
Ambrus, B\'ar\'any and Grinberg~\cite[Theorem 1]{ABG} give the bound
$\lceil d/2\rceil$ for a prescribed subset size in a $d$-dimensional normed
space. For the Euclidean ball, Pinasco~\cite[Theorem 1.1]{Pin} gives the
sharp dimension-dependent bound and treats equality in dimensions at
least three. Both bounds give $S_n\le1$ in the plane. To pass from sets to
lists, one may first contract the list slightly into the open disk,
perturb its entries by distinct small vectors of sum zero to remove
coincidences, and then take a limit. Here we prescribe
the size of the list, require unit lengths and choose exactly two indices.
The integer multiplicities in Theorem~\ref{thm:models} determine the loss
from~$1$. The four-vector decomposition in that theorem is classical
\cite[Proposition 4.2]{HKLW}. We include a proof for completeness.

\section{Reduction to planar lines}\label{sec:reduce}
For $U\in\F_n$ the normalized rows $v_i=\sqrt{n/2}\,u_i$ satisfy
\begin{equation}\label{eq:tight}
 \norm{v_i}=1,\qquad
 \sum_{\ell=1}^n\ip{x}{v_\ell}\ip{y}{v_\ell}
       =\frac n2\ip{x}{y}
 \qquad (x,y\in\R^2).
\end{equation}
We call such a list a \emph{frame} for the rest of the proof.
Conversely, rescaling any frame by $\sqrt{2/n}$ gives a matrix in
$\F_n$. In any orthonormal coordinates $v_i=(a_i,b_i)$, the second
condition in \eqref{eq:tight} is equivalent, for unit vectors, to
\begin{equation}\label{eq:moments}
 \sum_i a_i^2=n/2,\qquad \sum_i a_i b_i=0.
\end{equation}
Indeed, the trace fixes the sum of the $b_i^2$.

Put $q_{ij}=\ip{v_i}{v_j}$, $g_{ij}=|q_{ij}|$ and
$m(v)=\min_{i<j}g_{ij}$. For $B=U_{ij}$,
\[
 BB^{\trans}=\frac2n\begin{pmatrix}1&q_{ij}\\ q_{ij}&1\end{pmatrix}.
\]
Its eigenvalues are $2(1\pm g_{ij})/n$. Thus $B$ is invertible exactly
when $g_{ij}<1$, in which case
\begin{equation}\label{eq:cost}
 \norm{B^{-1}}_2=\sqrt{\frac{n}{2(1-g_{ij})}}.
\end{equation}
The frame spans the plane, so $m(v)<1$. The right side of
\eqref{eq:cost} increases strictly with $g_{ij}$. In particular the
minimum defining $b(U)$ occurs at every pair with $g_{ij}=m(v)$.

Identify $\R^2$ with $\mathbb C$. The planar diagram vector
\[
 \D(a,b)=(a^2-b^2,2ab)
\]
is complex squaring. Its use for tight frames is classical
\cite[Proposition 2.1]{Diag}, and it also appears in the two-column
GTZ problem~\cite{Nest}. By \eqref{eq:moments}, a list of unit vectors
is a frame exactly when $z_i=\D(v_i)$ form a balanced list. Conversely,
taking arbitrary unit square roots of the $z_i$ recovers a frame, with just
the freedom of changing signs. Every orthogonal map of the complex plane
has the form $w\mapsto \lambda w$ or $w\mapsto\lambda\overline w$ with
$|\lambda|=1$. Squaring replaces $\lambda$ by $\lambda^2$ in either
case. Since every unit scalar has a unit square root, this gives a
bijection of the two types of equivalence classes.

Direct multiplication gives $\ip{z_i}{z_j}=2q_{ij}^2-1$, whence
\begin{equation}\label{eq:sums}
 \norm{z_i+z_j}=2g_{ij},\qquad \norm{z_i-z_j}^2=4(1-g_{ij}^2).
\end{equation}
Thus $S_n=2H_n$, where $H_n=\max_v m(v)$ over frames. The regular
$n$-gon gives a balanced list, so frames exist. Both spaces are compact,
and the functions optimized here are continuous by \eqref{eq:cost}
and \eqref{eq:sums}. This proves attainment and \eqref{eq:conversion}.
It remains to determine $H_n$ and the frames that realize it.

\section{A partition from the signs of triples}\label{sec:partition}

The critical value is the smallest absolute inner product in the
five-row example. Recall the numbers $p$ and $c$ from Theorem~\ref{thm:models}.
They satisfy
\begin{equation}\label{eq:gold}
 \frac14<p<\frac13,\quad c=1-2p^2,\quad 2c^2-1=p,\quad p^2+c^2=\frac34.
\end{equation}
In this section the $v_i$ need only be unit vectors with $m(v)\ge p$.
In particular, all $q_{ij}$ are nonzero. Define
\[
 T_{ijk}=q_{ij}q_{ik}q_{jk},\qquad
 i\sim j\quad\Longleftrightarrow\quad T_{ij\ell}>0\text{ for every }\ell.
\]
Changing the sign of a vector leaves every $T_{ijk}$ unchanged. The
relation is reflexive and symmetric. For transitivity, if $i\sim j$
and $i\sim k$, then
\[
 0<T_{ijk}T_{ij\ell}T_{ik\ell}
   =(q_{ij}q_{ik}q_{i\ell})^2 T_{jk\ell}
\]
for each $\ell$, so $j\sim k$. Membership in one class does not yet
imply parallelism.

\begin{lemma}\label{lem:triple}
Write $s=g_{ij}$, $u=g_{ik}$ and $w=g_{jk}$.
If $i\not\sim j$, then $s\le c$.
If $T_{ijk}>0$ and $s\le\min(u,w)$, then $uw\ge s$.
Under the latter hypotheses, if $i,j,k$ belong to three distinct classes,
then $(s,u,w)=(p,c,c)$.
\end{lemma}

\begin{proof}
The three vectors have a singular Gram matrix, so
\begin{equation}\label{eq:gram}
 1-s^2=u^2+w^2-2T_{ijk}.
\end{equation}
If $i\not\sim j$, choose a witness $k$ with $T_{ijk}<0$. The right side
is $u^2+w^2+2suw\ge 2(1+s)p^2$. Dividing by $1+s$ gives $s\le c$.

For a positive triple, \eqref{eq:gram} yields
\[
 (u-sw)(w-su)=(1-s^2)(uw-s),\qquad
 (uw-s)^2=(1-u^2)(1-w^2).
\]
Since $s\le u,w\le 1$, both factors on the left of the first identity
are nonnegative. Thus $uw\ge s$ if $s<1$, and the case $s=1$ is
immediate. With three distinct classes we also have $u,w\le c$.
The second identity now gives $uw-s\ge 1-c^2$, so
\[
   p\le s\le uw-1+c^2\le 2c^2-1=p .
\]
Equality forces $u=w=c$.
\end{proof}

\begin{lemma}\label{lem:partition}
If there are at least four classes, some triple has absolute inner
products $p,c,c$. In particular, $m(v)>p$ implies that there are at
most three classes.
\end{lemma}

\begin{proof}
Choose $i,j,k,\ell$ in distinct classes and put
$\beta_a=q_{ia}\det(v_i,v_a)$. Among $\beta_j,\beta_k,\beta_\ell$,
two have nonnegative product, say $\beta_j\beta_k\ge0$. Resolving
$v_j$ and $v_k$ along $v_i$ and $Jv_i$ gives
\[
   T_{ijk}=(q_{ij}q_{ik})^2+\beta_j\beta_k>0.
\]
Relabel this triple so that $g_{ij}$ is least and apply
Lemma~\ref{lem:triple}.
\end{proof}

\section{Two projection inequalities}\label{sec:projections}

Let $v$ again be a frame, with $m(v)\ge p$, and fix $0<h\le m(v)$.
Take a nonempty set $A$ of indices contained in at most two classes.
Every triple in $A$ has positive product, since two indices belong to the
same class. Choose $i,j\in A$ minimizing $g_{ij}$ on $A\times A$.
Allowing $i=j$ includes singletons. Change signs so that
$x=v_i$ and $y=\pm v_j$ have $\ip{x}{y}=s=g_{ij}>0$, and set
\[
 L_\ell=\ip{x}{v_\ell}\ip{y}{v_\ell}.
\]
For $\ell\in A$, positivity gives $L_\ell=g_{i\ell}g_{j\ell}$.
The choice of $i,j$ and Lemma~\ref{lem:triple}, followed by
\eqref{eq:tight}, give
\begin{equation}\label{eq:basic}
 L_\ell\ge s \quad(\ell\in A),\qquad \sum_{\ell=1}^n L_\ell=\frac n2s .
\end{equation}
The two estimates differ in how they account for indices outside $A$.

\begin{lemma}[One class]\label{lem:one}
If $A$ is contained in one class and $a=|A|<n$, then $a<n/2$ and
\begin{equation}\label{eq:one}
 h^2\le\frac{n/2-a}{n-a}.
\end{equation}
Equality implies $m(v)=h$. In that case there is a unit vector $f$
such that $\ip{f}{v_\ell}^2$ equals $1$ on $A$ and $h^2$ off $A$.
\end{lemma}

\begin{proof}
Now $T_{ij\ell}>0$ even for $\ell\notin A$, so $L_\ell\ge h^2$ there.
By \eqref{eq:basic},
\[
 0<(n-a)h^2\le(n/2-a)s\le n/2-a ,
\]
where the middle inequality first forces $a<n/2$. Equality in
\eqref{eq:one} forces $s=1$, hence $x=y$. With $f=x$, each squared
projection must attain its lower bound in the sum. Since $A$ has a
nonempty complement, an absolute inner product equals $h$.
\end{proof}

\begin{lemma}[Two classes]\label{lem:two}
If $A$ is contained in at most two classes and $M=|A|$, then
\begin{equation}\label{eq:two}
 M(1+h)\le n .
\end{equation}
Equality implies $m(v)=h$. In that case there is a unit vector $f$ such
that $\ip{f}{v_\ell}^2$ equals $(1-h)/2$ on $A$ and $1$ off $A$.
\end{lemma}

\begin{proof}
Use the bisector $e=(x+y)/\sqrt{2(1+s)}$. For any unit $z$,
\begin{equation}\label{eq:bis}
 2\ip{e}{z}^2=1-s+2\ip{x}{z}\ip{y}{z}.
\end{equation}
Indeed, in the basis $(e,Je)$ the first coordinates of $x,y$ are both
$\sqrt{(1+s)/2}$, and the second coordinates are opposite with square
$(1-s)/2$. Multiplying out gives \eqref{eq:bis}. Thus
$\ip{e}{v_\ell}^2\ge(1+s)/2$ on $A$. Summing, we obtain
\[
 n=2\sum_\ell\ip{e}{v_\ell}^2\ge M(1+s)\ge M(1+h).
\]
Equality gives $s=h$, hence $m(v)=h$, since $h<1$ and the minimizing
indices are then distinct. The projections onto $e$ vanish off $A$
and have square $(1+h)/2$ on $A$. The perpendicular $f=Je$ therefore has
the required projections.
\end{proof}

\section{Extremizers on three lines}\label{sec:large}

We first determine the multiplicities forced by either equality profile.
Let $a,b>0$ be integers with $a+2b=n$, and let $0<r<1$. For the list
$F(a,b;r)$ in \eqref{eq:model}, the mixed moment in
\eqref{eq:moments} vanishes. The remaining condition reads
\begin{equation}\label{eq:fan}
    a+2br^2=n/2,\qquad\text{or equivalently}\qquad 4br^2=2b-a.
\end{equation}
When this holds, $r^2<1/2$ and
\begin{equation}\label{eq:min}
 m(F(a,b;r))=\min\{r,1-2r^2\}.
\end{equation}
The two terms correspond to a pair meeting the axis and a pair on the
two other lines, respectively.

\begin{lemma}\label{lem:counts}
Suppose \eqref{eq:fan} holds. If some unit vector $f$ satisfies
$\ip{f}{v_i}^2\in\{1,r^2\}$ for all rows of a frame, then that frame
is equivalent to $F(a,b;r)$.
\end{lemma}
\begin{proof}
Use $f$ as the first axis and make all first coordinates positive.
Only $e_1,w_+(r),w_-(r)$ are possible. If their counts are $a',b_+,b_-$,
the mixed moment gives $(b_+-b_-)r\sqrt{1-r^2}=0$, so $b_+=b_-$.
The other moment reads $a'+(n-a')r^2=n/2$. Since $r<1$, comparison
with \eqref{eq:fan} gives $a'=a$, and then $b_+=b_-=b$.
\end{proof}

\subsection*{The cases $3k$ and $3k+1$}
For $n=3k$ with $k\ge1$ take $(a,b,h)=(k,k,1/2)$. For $n=3k+1$
with $k\ge2$ take
\[
  a=k+1,\qquad b=k,\qquad h=\sqrt{\frac{k-1}{4k}} .
\]
In both cases $p<h\le1/2$, since in the second case $h^2\ge1/8>1/9$.
Taking $r=h$ satisfies \eqref{eq:fan}. Also $1-2h^2\ge h$, so
\eqref{eq:min} gives a frame with $m=h$.

Conversely, suppose $m(v)\ge h$. By Lemma~\ref{lem:partition} there are
at most three classes. The largest contains at least
$\lceil n/3\rceil=a$ indices. Choose exactly $a$ of them for $A$.
Since $h^2=(n/2-a)/(n-a)$, equality holds in Lemma~\ref{lem:one}.
This gives $m(v)=h$, and Lemma~\ref{lem:counts} gives the claimed model.
Thus $H_n=h$ with exactly one extremal class.

\subsection*{The case $3k+2$ with $k\ge2$}
Here take
\[
 a=k,\quad b=k+1,\quad h=\frac{k}{2(k+1)},\quad
 r=\sqrt{\frac{1-h}{2}}=\sqrt{\frac{k+2}{4(k+1)}} .
\]
Now $p<1/3\le h<1/2<r$. Equation~\eqref{eq:fan} holds, and
$1-2r^2=h$, so the other term in \eqref{eq:min} is decisive.

If $m(v)\ge h$, there are again at most three classes. Allowing empty
classes, the smallest contains at most $\lfloor n/3\rfloor=k$ indices.
Choose $M=2(k+1)$ indices from the other two. Since $M(1+h)=n$,
Lemma~\ref{lem:two} forces $m(v)=h$ and gives the profile with squared
projections $1$ and $r^2$. Lemma~\ref{lem:counts} again proves uniqueness.

In all three cases $\D(w_\pm(r))=w_\pm(2r^2-1)$, and
$2r^2-1=-a/(2b)$ by \eqref{eq:fan}. This proves the circle classification
in Theorem~\ref{thm:models} for these values of $n$.

\section{The two exceptional sizes}\label{sec:small}

\subsection*{Four rows}
For $n=4$, \eqref{eq:tight} with $x=y=v_i$ gives
$\sum_{j\ne i}q_{ij}^2=1$ for each $i$. Adding the first three equations
and subtracting the fourth yields
\[
 q_{12}^2+q_{13}^2+q_{23}^2=1.
\]
By \eqref{eq:gram}, $q_{12}q_{13}q_{23}=0$. After a permutation,
$v_1,v_2$ form an orthonormal basis. In the direction of $v_3$ this
basis contributes $1$ to the sum of squared projections, and $v_3$
contributes another $1$. Thus $v_4\perp v_3$. Conversely, two
orthonormal bases form a frame. This recovers the decomposition of
\cite[Proposition 4.2]{HKLW} and proves that $m(v)=H_4=0$ for every frame.

Send one basis to the coordinate axes. Of the two remaining lines
choose the one closer to the first axis, breaking a tie arbitrarily.
Reflections and sign changes put the second basis in the form
$w_+(t),Jw_+(t)$ with $1/\sqrt2\le t\le1$. The invariant
$\max_{i<j}g_{ij}$ equals $t$, so the parameter is unique.
Since $\D(Jx)=-\D(x)$, the two bases give two antipodal pairs.
Conversely, every such pair of pairs lifts to two bases.

\subsection*{Five rows}
The three-line construction with $(a,b)=(1,2)$ gives $m=1/4$,
which is less than $p$. Instead take the directions at angles
$0,\pm\pi/5,\pm2\pi/5$. Their squares form a regular pentagon, so
the list is a frame. For clarity, if $\zeta=\exp(2\pi\mathrm i/5)$,
the sum of the fifth roots of unity gives $t^2+t-1=0$ for
$t=\zeta+\zeta^{-1}>0$. Hence
\[
 2\cos(2\pi/5)=t=2p,\qquad
 2\cos(\pi/5)=-(\zeta^2+\zeta^{-2})=1+t=2c.
\]
The acute angle between any two of the five lines is $\pi/5$ or
$2\pi/5$, so $m=p$.

Suppose $m(v)\ge p$. If there were at most three classes,
four indices could be chosen from the two largest classes, allowing
empty classes. Lemma~\ref{lem:two} would
give $4(1+p)\le5$, contradicting $p>1/4$. By
Lemma~\ref{lem:partition}, a triple has absolute inner products $p,c,c$.
Put the common endpoint of the two $c$-pairs at $e_1$. After sign changes
the other two vectors are $w_+(c)$ and $w_-(c)$, since coincidence
would give an absolute inner product of $1$.

The remaining two vectors have first coordinates of absolute value at
least $p$. The sum of their squares is
\[
 \frac52-1-2c^2=2p^2
\]
by \eqref{eq:gold}. Both first coordinates may therefore be taken to
be $p$. The mixed moments of the first three rows cancel, so the last
two vectors have opposite second coordinates. They are $w_\pm(p)$.
This proves uniqueness and $H_5=p$.
Squaring gives $e_1,w_\pm(p),w_\pm(-c)$ by \eqref{eq:gold}.

\subsection*{Conclusion}
We have classified every maximizing frame. The correspondence of
Section~\ref{sec:reduce} proves Theorem~\ref{thm:models} and gives
\[
 S_{3k}=1,\qquad S_{3k+1}=\sqrt{1-1/k},\qquad S_{3k+2}=\frac{k}{k+1}
 \quad (k\ge2).
\]
The first two formulas also hold for $k=1$, while $S_5=2p$.
Substitution into \eqref{eq:conversion} gives Theorem~\ref{thm:main}.
In particular $C_5^2=d_5^2=(5+\sqrt5)/2$.

\begin{proof}[Proof of Corollary~\ref{cor:limits}]
Rationalization gives
\[
 \delta_n=1-\frac{1}{\sqrt{2-S_n}}
 =\frac{1-S_n}{\sqrt{2-S_n}\,(1+\sqrt{2-S_n})}.
\]
The denominator tends to $2$ in both residue classes. For $k\ge2$,
\[
 k(1-S_{3k+1})=\frac{1}{1+\sqrt{1-1/k}}\longrightarrow\frac12,
 \qquad k(1-S_{3k+2})=\frac{k}{k+1}\longrightarrow1.
\]
Multiplication by $(3k+j)/k\to3$ for $j=1,2$ gives the two limits.
\end{proof}

\newpage
\section{Formal verification}\label{sec:lean}

The accompanying Lean~4~\cite{Lean} project in \id{anc/} proves
Theorems~\ref{thm:main} and~\ref{thm:models} and
Corollary~\ref{cor:limits}. We give a guide to the statements so that
the quantifiers, norms and equality conditions can be checked separately
from the proof.

\paragraph{Problem specification.}
The file \id{Problem.lean} imports only Mathlib. It defines admissibility
using the matrix equation $U^{\trans}U=I_2$ and a sum of two squares for each
row. A candidate cost requires $i<j$ and a nonzero determinant. The norm
is the operator norm of the inverse matrix acting on Euclidean space.
The inner and outer optimizations are defined by infimum and supremum
over the corresponding sets of real values. The circle objective uses
Euclidean distances written in coordinates.

\paragraph{Proof and comparison.}
The file \id{EqualGTZ.lean} develops the proof independently of the
specification. In particular, it derives \eqref{eq:cost} by bounding
a quadratic form and exhibiting an equality vector.
The file \id{Alignment.lean} imports both modules and proves equality
of the two definitions of each objective. Its final theorems use the
vocabulary of \id{Problem.lean}. The file \id{CircleResults.lean}
gives the orthogonal action on the circle, the explicit point lists
and the two-term sum problem. The following names are entry points
in the last two files.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration in the indicated namespace\\
\midrule
\multicolumn{2}{@{}l}{\id{GTZAlignment}}\\
Attainment in \eqref{eq:constant} &
  \id{inner\_minimum}, \id{outer\_maximum}\\
Least uniform bound & \id{best\_possible}\\
Three congruence classes &
  \id{divisible}, \id{residue\_one}, \id{residue\_two}\\
Small sizes & \id{exceptional\_four}, \id{exceptional\_five}\\
Matrix and circle & \id{conversion}, \id{circle\_extremizers}\\
Corollary~\ref{cor:limits} & \id{leading\_constants}\\
\midrule
\multicolumn{2}{@{}l}{\id{GTZCircle}}\\
Circle models & \id{three\_zero}, \id{three\_one}, \id{three\_two}\\
Small circle models & \id{four\_points}, \id{five\_points}\\
Cyclic symmetry & \id{regularFive\_rotation}\\
Pair sums & \id{S\_zero}, \id{S\_one}, \id{S\_two}, \id{S\_five}\\
Equivalence of objectives & \id{sum\_classification}, \id{sum\_conversion}\\
\bottomrule
\end{tabular}
\end{center}

The equality statements use an orthogonal matrix and an explicit bijection
of index sets, with independent signs only for the rows. The four-row
parameter is specified by $0\le t\le1$ and $t^2\ge1/2$. The pentagon is
specified by its radical coordinates. Lean also checks that the five
points are distinct and that one rotation sends each vertex to the
next in cyclic order. The trigonometric interpretation of the coordinates,
the historical discussion and the illustration are outside the formal statements.

\paragraph{Reproducibility.}
The project pins Lean 4.38.0-rc2 and a Mathlib revision in the supplied
manifest. In the \id{anc/} directory run \id{lake exe cache get},
\id{lake build} and \id{lake env python verify.py}. The last command
recompiles all four sources in a fresh directory, checks the axioms
of all 404 named source declarations and replays the exported proofs
with their dependencies. The only axioms reported were \id{propext},
\id{Classical.choice} and \id{Quot.sound}. The log \id{audit.log}
records acceptance by \id{leanchecker}, \id{leanchecker-paranoid},
\id{con-ron} and \id{con-leche}. See \id{README.md} for the exact
environment and the optional numerical examples.

\section*{Methodology}
Under the author's direction, OpenAI Codex (GPT-6) searched the
literature, derived the formulas and proofs, developed and tested the Lean
formalization, and drafted and revised the manuscript and its \LaTeX{}
source. Python and NumPy were used to check examples by singular value
decomposition. The numerical checks play no role in the proofs.


\begin{thebibliography}{9}
\raggedright
\setlength{\itemsep}{8pt}
\bibitem{ABG}
G.~Ambrus, I.~B\'ar\'any and V.~Grinberg.
\href{https://doi.org/10.1016/j.laa.2016.02.035}{Small subset sums}.
\emph{Linear Algebra Appl.} \textbf{499} (2016), 66--78.
\arxiv{1502.04027}.

\bibitem{Diag}
M.~S.~Copenhaver, Y.~H.~Kim, C.~Logan, K.~Mayfield, S.~K.~Narayan,
M.~J.~Petro and J.~Sheperd.
\href{https://doi.org/10.7153/oam-08-02}{Diagram vectors and tight frame
scaling in finite dimensions}.
\emph{Oper. Matrices} \textbf{8} (2014), no.~1, 73--88.
\arxiv{1303.1159}.

\bibitem{Lean}
L.~de Moura and S.~Ullrich.
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{The Lean 4 theorem
prover and programming language}.
In \emph{Automated Deduction -- CADE 28},
Lecture Notes in Computer Science \textbf{12699}, Springer, 2021, 625--635.

\bibitem{GTZ}
S.~A.~Goreinov, E.~E.~Tyrtyshnikov and N.~L.~Zamarashkin.
\href{https://doi.org/10.1016/S0024-3795(96)00301-1}{A theory of
pseudoskeleton approximations}.
\emph{Linear Algebra Appl.} \textbf{261} (1997), 1--21.

\bibitem{HKLW}
D.~Han, K.~Kornelson, D.~Larson and E.~Weber.
\href{https://doi.org/10.1090/stml/040}{\emph{Frames for Undergraduates}}.
Student Mathematical Library \textbf{40}, American Mathematical Society,
Providence, RI, 2007.

\bibitem{Nest}
Y.~Nesterenko.
Submatrices with the best-bounded inverses: the equality criterion for
$\R^{n\times 2}$. Preprint, 2026. \arxiv{2604.14050}.

\bibitem{Pin}
D.~Pinasco.
Small subset sums in Euclidean space: the sharp constant and its
extremal families. Preprint, 2026. \arxiv{2611.39059}.

\bibitem{SP}
R.~Sengupta and M.~A.~Pautov.
\href{https://doi.org/10.7868/S3034504926050142}{On the submatrices with
the best-bounded inverses}.
\emph{Dokl. RAN. Math. Inf. Proc. Upr.} \textbf{532} (2026), 115--120
(in Russian). English preprint, \arxiv{2604.05944}.

\bibitem{Sun}
B.~Sun.
Selecting $2\times 2$ submatrices with optimally bounded inverses.
Preprint, 2026. \arxiv{2611.34506}.
\end{thebibliography}
\end{document}